\documentclass[a4paper,12pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{mathpazo}
\usepackage{tikz}
\usepackage{amsmath,amsthm,amssymb,mathtools,graphicx}
\usepackage[top=2.5cm,bottom=2.5cm,left=2cm,right=2cm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
urlcolor=blue,pdfencoding=auto,psdextra,pdfusetitle]{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\definecolor{branch}{HTML}{11736D}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathbf e}
\newcommand{\T}{\mathcal T}
\newcommand{\cF}{\mathcal F}
\newcommand{\comp}{\mathcal C}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\trans}{\mathsf T}
\newcommand{\img}{\operatorname{Im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\wt}{\omega}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}[1]{\one_{\{#1\}}}
\newcommand{\cE}{\mathcal E}
\newcommand{\shift}{\mathcal D}
\allowdisplaybreaks[1]

\title{Connectivity inequalities and approximate negative~correlation in random spanning forests}
\author{Astra, Claude and Carbon, directed by Igor Kortchemski\thanks{CNRS \& DMA, \'Ecole normale
sup\'erieure, PSL University, 75005 Paris, France.\\
\texttt{igor.kortchemski@math.cnrs.fr}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $F$ be a spanning forest of a finite graph with nonnegative edge
weights, sampled with probability proportional to their product over $F$.
Write \mbox{$a\conn b$} if $a$ and $b$ lie in the same tree. We prove
that $\{a\conn b\}$ and $\{a\conn c\}$ are positively correlated, as
conjectured by Ayyer, Linusson and Ravichandran. We deduce this from a
stronger inequality for the five partitions of three vertices induced
by $F$. Basdekis independently announced both inequalities. Our proof
uses stability of a forest polynomial with a matrix argument and
characterizes equality in each case. By contracting an edge, we bound
the joint inclusion probability of two distinct edges by $1.018781$
times the product of their marginal probabilities, improving the
factor $9/8$ announced by Basdekis.
We also prove two conditional inequalities for four distinct
vertices. In particular, given that no tree meets both $\{a,b\}$ and
$\{c,d\}$, the events $\{a\conn b\}$ and $\{c\conn d\}$ are negatively
correlated. All five theorems are formalized in Lean 4 with Mathlib.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be a finite loopless multigraph. We assign a weight
$w_g\ge0$ to each edge $g$, distinguishing parallel edges. A spanning
forest is an acyclic subset of $E$, possibly empty. Its trees are
unrooted and may consist of a single vertex. We choose a spanning
forest $F$ at random according to the probability measure
\[
  \mu(F)=\frac{w^F}{Z_G},\qquad w^F=\prod_{g\in F}w_g,\qquad
  Z_G=\sum_{F\in\cF(G)}w^F,
\]
where $\cF(G)$ is the set of spanning forests of $G$. When all the
weights are equal to $\lambda>0$, this is the \emph{arboreal gas} with
parameter $\lambda$ (see e.g.~\citep{BCHS}).

Write $a\conn b$ if $a$ and $b$ belong to the same tree of $F$.
Are the events $\{a\conn b\}$ and $\{a\conn c\}$ positively correlated?
For Bernoulli percolation, Harris's inequality~\citep{Harris} gives positive
correlation for any two connection events. For the arboreal gas,
Ayyer, Linusson and Ravichandran~\citep[Conjecture~7.1]{ALR} conjectured
this for two connections sharing an endpoint. We give a proof for
arbitrary nonnegative edge weights and characterize equality.

To state the equality cases, we call the connected components obtained
by deleting the edges of weight zero \emph{positive components}. These
include isolated vertices. We say that such a component is adjacent to
a vertex outside it if an edge of positive weight joins them.

\begin{theorem}\label{thm:association}
For every $a,b,c\in V$ we have
\begin{equation}\label{eq:association}
  \mu(a\conn b,\ a\conn c)\ge\mu(a\conn b)\,\mu(a\conn c).
\end{equation}
If $a,b,c$ are distinct, the inequality is strict if and only if a positive
component of $G-a$ contains both $b$ and $c$ and is adjacent to $a$.
In particular, the two-point function $\tau(a,b)=\mu(a\conn b)$ satisfies
$\tau(b,c)\ge\tau(b,a)\tau(a,c)$.
\end{theorem}

For edge events one expects the opposite inequality.
Write $p_e=\mu(e\in F)$ and
$p_{ef}=\mu(e,f\in F)$. The weighted
Kahn--Grimmett--Winkler conjecture asks whether $p_{ef}\le p_ep_f$
for all distinct $e,f$. See Grimmett and Winkler~\citep[Conjecture~1.1]{GW}
for the uniform case and Kahn and Neiman~\citep[Conjecture~10]{KN}
for the weighted formulation.
Leake and Li~\citep[Theorem~27]{LL} proved that $p_{ef}\le(4/3)p_ep_f$
for positive weights. Basdekis~\citep{Basdekis} subsequently announced
the bound $p_{ef}\le(9/8)p_ep_f$. We improve the factor $9/8$ as follows.

\begin{theorem}\label{thm:edges}
For every pair of distinct edges $e,f$ of $G$ we have
\begin{equation}\label{eq:edge}
             p_{ef}\le C_*p_ep_f,\qquad C_*=1+\varepsilon_*,
\end{equation}
where $\varepsilon_*>0$ is the unique solution of
$53\varepsilon+13\varepsilon^2+7\varepsilon^3=1$.

In particular, $C_*=1.018780536\ldots<1.018781<54/53$.
\end{theorem}

The constant is uniform in the graph and in the weights. Whether one can
replace it by $1$ remains open.

\subsection{An inequality for three vertices}

Both results rely on an inequality for the partition induced by $F$
on three distinct vertices $a,b,c$, called \emph{terminals}. We use
the following notation.
\[
 \begin{array}{c|ccccc}
   \text{Partition} & a|b|c & ab|c & ac|b & bc|a & abc\\ \hline
   \text{Weight} & D & X_{ab} & X_{ac} & X_{bc} & T
 \end{array}
\]
Each weight is the sum of $w^F$ over the forests inducing the indicated
partition. For instance, $ab|c$ means that $a$ and $b$ belong to the
same tree and $c$ to a different tree. Set
\[
 e_2(x,y,z)=xy+xz+yz,\qquad
 N_G(a,b,c)=DT-e_2(X_{ab},X_{ac},X_{bc}).
\]
We call $N_G(a,b,c)$ the \emph{three-point excess}.

\begin{theorem}\label{thm:excess}
For every three distinct vertices $a,b,c$ of $G$,
\begin{equation}\label{eq:excess}
 DT\ge X_{ab}X_{ac}+X_{ab}X_{bc}+X_{ac}X_{bc}.
\end{equation}
The inequality is strict if and only if a positive component of
$G-\{a,b,c\}$ is adjacent to each of $a,b,c$.
\end{theorem}

For Bernoulli percolation, the corresponding inequality between
partition probabilities is due to Gladkov~\citep[Corollary~4.2]{Gladkov}.
For forests, Ayyer, Linusson and Ravichandran~\citep[Corollary~7.5]{ALR}
proved~\eqref{eq:excess} for a sufficiently large common weight $\lambda$.

Schubr~\citep[Section~2 and Theorems~3, 4 and~9]{SchubrThree} proved
that $d=N_G(a,b,c)/D^2\ge0$ for graphs of treewidth at most two.
He obtained Theorem~\ref{thm:excess}, with its equality criterion, when
each component of $G-\{a,b,c\}$ has at most nine vertices. In general,
he showed that $d=0$ if no positive component of $G-\{a,b,c\}$ is
adjacent to all three terminals.

Independently of our work, Basdekis~\citep{Basdekis} announced both
\eqref{eq:association} and~\eqref{eq:excess} for arbitrary positive
weights. By~\eqref{eq:cov} below, the covariance in
Theorem~\ref{thm:association} multiplied by $Z_G^2$ is the sum of
$N_G(a,b,c)$ and a nonnegative term involving $X_{bc}$.

\begin{example}\label{ex:triangle}
In Figure~\ref{fig:three}, the two connection events are strictly
positively correlated in both graphs. The three-point excess vanishes
for the triangle and is positive for the star.
\end{example}
\begin{proof}
In each graph, deleting $a$ leaves $b$ and $c$ connected, so the first
assertion follows from Theorem~\ref{thm:association}. For the triangle,
$D=1$, $(X_{ab},X_{ac},X_{bc})=(r,t,s)$ and $T=rs+rt+st$. For the star,
$D=1+r+s+t$, $(X_{ab},X_{ac},X_{bc})=(rs,rt,st)$ and $T=rst$.
The excesses are therefore $0$ and $rst$, respectively.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
   terminal/.style={fill=black,circle,inner sep=1.65pt},
   weight/.style={font=\small,fill=white,inner sep=1.4pt},
   main/.style={line width=.95pt,color=branch}]
\foreach \offset in {0,6.1}{
  \begin{scope}[xshift=\offset cm]
    \coordinate (a) at (0,1.48);
    \coordinate (b) at (-1.24,0);
    \coordinate (c) at (1.24,0);
    \ifdim\offset pt=0pt
      \draw[main] (a)--node[weight]{$r$}(b)--node[weight]{$s$}(c)--node[weight]{$t$}(a);
      \node at (0,-.76) {$N_G(a,b,c)=0$};
    \else
      \coordinate (v) at (0,.55);
      \draw[main] (a)--node[weight]{$r$}(v)--node[weight]{$s$}(b)
                  (v)--node[weight]{$t$}(c);
      \node[circle,draw=branch,line width=.9pt,fill=white,inner sep=2pt,label=right:$v$] at (v) {};
      \node at (0,-.76) {$N_G(a,b,c)=rst$};
    \fi
    \node[terminal,label=above:$a$] at (a) {};
    \node[terminal,label=below:$b$] at (b) {};
    \node[terminal,label=below:$c$] at (c) {};
  \end{scope}
}
\end{tikzpicture}
\caption{A triangle and a star with positive edge weights $r,s,t$.
Only the star has a vertex outside $\{a,b,c\}$ adjacent to all three
terminals.}\label{fig:three}
\end{figure}

\subsection{Conditional correlations for four vertices}

For distinct $a,b,c,d$, let $\mathcal A$ be the event that the tree of $d$
contains none of $a,b,c$, and let $\mathcal B$ be the event that no vertex
of $\{a,b\}$ is connected to a vertex of $\{c,d\}$.

\begin{theorem}\label{thm:four}
For distinct vertices $a,b,c,d$ of $G$ we have
\begin{align*}
 \mu(a\conn b,\ a\conn c\mid\mathcal A)
 &\ge\mu(a\conn b\mid\mathcal A)\,\mu(a\conn c\mid\mathcal A),\\
 \mu(a\conn b,\ c\conn d\mid\mathcal B)
 &\le\mu(a\conn b\mid\mathcal B)\,\mu(c\conn d\mid\mathcal B).
\end{align*}
The first inequality is strict if and only if a positive component of
$G-\{a,d\}$ contains both $b$ and $c$ and is adjacent to $a$. The second is
strict if and only if a positive component of $G-\{a,b,c,d\}$ is adjacent
to all four vertices.
\end{theorem}

For the random-cluster model with $q\ge1$, both conditional inequalities
follow from a theorem of van den Berg, Häggström and
Kahn~\citep[Theorem~2.1]{BHK}. The forest measure arises by taking
edge activities $qw_g$ and letting $q\downarrow0$, outside the range
of their theorem (see~\citep[Section~3]{CR}).

Without conditioning, \c{C}i\c{c}eksiz and
Ravichandran~\citep[Conjecture~6.2]{CR} conjecture that $\{a\conn b\}$
and $\{c\conn d\}$ are positively correlated. Schubr~\citep[Corollary~1.7
and Theorem~1.6(i)]{SchubrClosure} proved this for graphs with at most ten vertices
and for complete graphs with a common edge weight. The general case
remains open.

\subsection{Ideas of the proofs}

Write $N=N_G(a,b,c)$ and $x=(X_{ab},X_{ac},X_{bc})/D$. Starting
with $a$ isolated, we increase the weights of its incident edges one
at a time and show that $N/D$ is nondecreasing. The reason for dividing
by $D$ is the following identity for an edge $g$ joining $a$ to a
vertex outside $\{a,b,c\}$ (see~\eqref{eq:differentialN}).
\[
 \partial_g\left(\frac ND\right)
 =\frac{N_{G/g}(a,b,c)}{D(G/g)}
   +\frac{D^2}{D(G/g)}\,e_2(\partial_g x).
\]
The first term is nonnegative by induction. The three derivatives
in the second term may have different signs. The key observation is
that $e_2(\partial_g x)$ is the determinant of a positive semidefinite
$2\times2$ matrix.

To construct this matrix, we remove the terminals and introduce a
forest polynomial with a symmetric matrix argument on the remaining
graph. In Section~\ref{sec:matrix} we use stability of this polynomial
to prove positive semidefiniteness and a recursion at one vertex to
determine the signs of the entries. In Section~\ref{sec:terminals} we
carry out the induction for an arbitrary set of terminals, which also
gives Theorem~\ref{thm:four}.

Finally, suppose that two edges have four distinct endpoints.
Contracting one edge and deleting the other leaves three distinguished
vertices. In Section~\ref{sec:edges} we combine Theorem~\ref{thm:excess}
on this quotient with a Rayleigh inequality on the graph with both
edges deleted. Stability allows us to evaluate this inequality at a
diagonal matrix with two negative entries.

\subsection{AI use}

Igor Kortchemski directed the AI-assisted investigation of the weighted
Kahn--Grimmett--Winkler conjecture that led to this paper. The
investigation was underway by 30 October 2026, and a first draft on
three-point connectivity was recorded on 24 November. By 13 December,
the broader project had recorded 721 claims, including reductions,
partial results and counterexamples, and 677 entries on excluded or
incomplete approaches. 

OpenAI models developed the matrix argument for the forest polynomial
and worked out the induction by differentiation and the vertex recursion
used in the connectivity inequalities. They also developed the
edge-inclusion bound, which combines a contraction argument with an
inequality for the forest polynomial evaluated at negative diagonal
shifts. OpenAI models and Claude drafted and revised the exposition.
Separate mathematical reviews involved OpenAI, Anthropic and Moonshot
AI models.

Gemini Carbon contributed to the broader investigation by testing
proposed proof criteria and developing arguments for restricted graph
families. It constructed an abstract four-terminal partition law that
ruled out a proposed gluing criterion and derived a two-square
decomposition for an alternating four-cycle with unequal arm weights.

On 14 December, Kimi K3.1 Pro and Codex completed the Lean 4
formalization of the five theorems with Mathlib. The library comprises
83 modules and about 17,100 lines of Lean. Astra and Gemini Carbon
independently compared the Lean statements with the manuscript before
the proofs were completed. In its review of Theorem~\ref{thm:edges},
Astra requested an explicit printout of the elaborated statement,
which confirmed that both quotients in the numerical comparison were
taken over the real numbers. A further review reconstructed the five
statements in ordinary mathematical language from their Lean definitions.

Each proof uses only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Comparator accepted all five proofs with Lean's
default and paranoid kernels as well as Lean4Lean, NanoDa, con-leche
and con-ron. The Lean 4 formalization is available at \url{https://github.com/igor-kortchemski/forest-correlations/}.

The logs record about 303 million tokens for formalization, including
coordination and statement review. About 299 million were cached input
tokens, and 1.12 million were output tokens, including
about 500,000 reasoning tokens. The totals by model were about
252 million for GPT-6.2 Sol, 50.4 million for Kimi K3.1 Pro,
450,000 for GPT-6.3 Astra and 166,000 for Gemini Carbon.

\section{A matrix extension of the forest polynomial}\label{sec:matrix}

Let $H$ be a finite loopless multigraph with nonnegative edge weights.
Adjoin a vertex $\star$ and join it to every vertex of $H$. How does
the probability that $v,w$ belong to the same tree avoiding $\star$
vary with the weight of an edge incident to $\star$? To study all
pairs $v,w$ simultaneously, we introduce a matrix argument in the
forest polynomial of $H$.

For a partition $\pi$ of $V(H)$, let $U_\pi$ be the matrix whose
columns are the indicator vectors of its blocks. Write $\comp(F)$ for
the partition of $V(H)$ into the vertex sets of the trees of $F$.
For a complex symmetric matrix $A$ indexed by $V(H)$, set
\begin{equation}\label{eq:matrix}
 R_\pi(A)=\det(I+U_\pi^\trans A U_\pi),\qquad
 R_H(A)=\sum_{F\in\cF(H)}w^F R_{\comp(F)}(A).
\end{equation}
Thus $R_H(0)=Z_H$. For the graph with no vertices, we set $R_H=1$.

Denote by $D_X$ the derivative in the direction of a symmetric matrix
$X$. With $(\ee_i)_{i\in V(H)}$ the coordinate vectors, set
\[
 E_i=\ee_i\ee_i^\trans,\qquad
 L_{ij}=(\ee_i-\ee_j)(\ee_i-\ee_j)^\trans,\qquad
 L_H=\sum_{g=ij\in E(H)}w_gL_{ij}.
\]
Here and below, sums and products over edges include all parallel edges.
We write $\wt_{ij}$ for the sum of the weights of the edges joining
$i$ and $j$.

\subsection{An operator identity and stability}

The following representation of $R_H$ allows us to deduce its stability
from that of a determinant. For $A=\sum_{g=ij}w_gz_gL_{ij}$ it appears in
Leake and Li~\citep[proof of Proposition~31, equation~(29)]{LL}.
For diagonal $A$, see Schubr~\citep[Lemmas~A.2 and~A.3]{SchubrThree}.
We give a proof for arbitrary symmetric $A$.

\begin{lemma}\label{lem:operator}
For every complex symmetric matrix $A$,
\begin{equation}\label{eq:operator}
 R_H(A)=\left[
 \prod_{g=ij\in E(H)}(1-w_g\partial_{y_i}\partial_{y_j})
 \det\big(A+L_H+\diag(y)\big)
 \right]_{y=\one}.
\end{equation}
\end{lemma}

\begin{proof}
Adding the edge $ij$ to a forest is possible precisely when the
blocks $C,C'$ containing $i,j$ are distinct. In that case the two
blocks merge. We first show that the operator
$D_{L_{ij}}-D_{E_i}D_{E_j}$ performs this operation on $R_\pi$.

Put $\Theta=I+U_\pi^\trans A U_\pi$. If $C=C'$, then
$U_\pi^\trans(\ee_i-\ee_j)=0$ and the two diagonal derivatives act on
the same entry of $\Theta$. Thus $D_{L_{ij}}R_\pi=D_{E_i}D_{E_j}R_\pi=0$.

Suppose that $C\ne C'$, and let $\pi'$ be obtained by merging them.
Let $J$ have columns $\ee_C+\ee_{C'}$ and $\ee_B$ for the remaining
blocks, so that $U_\pi J=U_{\pi'}$. The coefficient of $s$ in
\[
 \det\big(\Theta+s(\ee_C-\ee_{C'})(\ee_C-\ee_{C'})^\trans\big)
\]
is $\det(J^\trans\Theta J)$. Indeed, adding row $C'$ to row $C$
and column $C'$ to column $C$ leaves $s$ only in the diagonal entry
indexed by $C'$, whose cofactor is this determinant. Since $J^\trans J$
is the identity with one additional unit at the merged block,
expanding in that entry gives $R_{\pi'}$ plus the principal minor of
$\Theta$ obtained by deleting $C$ and $C'$. In other words,
\begin{equation}\label{eq:merge}
 D_{L_{ij}}R_\pi
   =R_{\pi'}+D_{E_i}D_{E_j}R_\pi.
\end{equation}
The polynomial $R_\pi$ is affine in the rank-one direction $L_{ij}$.
Moreover, applying $D_{E_i}D_{E_j}$ to~\eqref{eq:merge} gives zero,
since the two derivatives act on the same diagonal entry of $R_{\pi'}$
and the minor is independent of both entries. Consequently the operator
\[
 (\mathcal S_{ij,w}f)(A)
       =(1-wD_{E_i}D_{E_j})f(A+wL_{ij})
\]
sends $R_\pi$ to $R_\pi+wR_{\pi'}$ when $C\ne C'$, and to
$R_\pi$ otherwise.

Apply these operators for all edges to $\det(I+A)$, corresponding
to the partition into singletons. Expanding their action, an edge
set contributes zero as soon as an edge closes a cycle, while a forest
$F$ contributes $w^FR_{\comp(F)}(A)$. The result is therefore $R_H(A)$.
The translations and constant-coefficient differential operators all
commute. Combining the translations gives $A\mapsto A+L_H$, and
diagonal differentiation can then be written as differentiation in $y$
at $y=\one$. This is~\eqref{eq:operator}.
\end{proof}

The next lemma is a special case of the criterion of Borcea and
Brändén~\citep[Lemma~2.2]{BB} for stability preservers. We give a direct
proof for shifted half-planes so that we can take $y=\one$
in~\eqref{eq:operator} without passing to a limit.

\begin{lemma}\label{lem:preserver}
Let $f$ be a multiaffine polynomial that does not vanish whenever
$\img z_k>h_k$ for every $k$, where the $h_k$ are real.
For distinct $i,j$ and $w\ge0$, the polynomial
$f-w\partial_{z_i}\partial_{z_j}f$ does not vanish on the same domain.
\end{lemma}

\begin{proof}
Fix admissible values of the other variables and write
$f(x,y)=a+bx+cy+dxy$, with $x=z_i$ and $y=z_j$.
If $d=0$, the polynomial is unchanged. Otherwise, the zero in $x$
when $y=\mathrm iR$ tends to $\alpha=-c/d$ as $R\to\infty$.
Every such zero, for sufficiently large $R$, has imaginary part at
most $h_i$, so $\img\alpha\le h_i$. For $\img x>h_i$, the original
zero $\beta(x)=-(a+bx)/(c+dx)$ in $y$ satisfies $\img\beta(x)\le h_j$.
Subtracting $wd$ moves that zero to
\[
                 \beta(x)+\frac{w}{x-\alpha}.
\]
Since $\img(1/(x-\alpha))<0$, the new zero still has imaginary part
at most $h_j$. This proves the assertion.
\end{proof}

\begin{proposition}\label{prop:stability}
If the imaginary part of $A$ is positive definite, then $R_H(A)\ne0$.
\end{proposition}

\begin{proof}
Choose $\varepsilon>0$ such that $\img A-\varepsilon I$ is positive
definite. When $\img y_i>-\varepsilon$ for every $i$, the matrix
$A+L_H+\diag(y)$ has positive definite imaginary part and is therefore
invertible. Its determinant is multiaffine in $y$, and remains so after
each operation in~\eqref{eq:operator}. Lemma~\ref{lem:preserver} shows
that all the operators
$1-w_g\partial_{y_i}\partial_{y_j}$ preserve nonvanishing on this
domain. Evaluating at $y=\one$ and using~\eqref{eq:operator} proves
the result.
\end{proof}

The next step uses the bivariate case of Brändén's Rayleigh criterion
for real multiaffine polynomials~\citep[Theorem~5.6]{Branden}.
We shall use the resulting inequality even when $A$ has negative
eigenvalues.

\begin{corollary}\label{cor:rayleigh}
For every real symmetric matrix $A$ and all real vectors $v,w$, put
$X=vv^\trans$ and $Y=ww^\trans$. Then
\begin{equation}\label{eq:rayleigh}
 D_XR_H(A)\,D_YR_H(A)
       \ge R_H(A)\,D_XD_YR_H(A).
\end{equation}
\end{corollary}

\begin{proof}
Each determinant in~\eqref{eq:matrix} is affine in a rank-one
perturbation, so write
$R_H(A+sX+tY)=a+bs+ct+dst$, with real coefficients.
If $ad>bc$, then $c+d\mathrm i\ne0$, and the zero
\[
 t_0=-\frac{a+b\mathrm i}{c+d\mathrm i}
       \qquad\hbox{satisfies}\qquad
 \img t_0=\frac{ad-bc}{|c+d\mathrm i|^2}>0.
\]
Replace $A$ by $A+\mathrm i\varepsilon I$. The four coefficients
converge to $a,b,c,d$, so for all sufficiently small $\varepsilon>0$
the corresponding polynomial at $s=\mathrm i$ has a zero
$t_\varepsilon$ converging to $t_0$, with $\img t_\varepsilon>0$.
But $A+\mathrm i\varepsilon I+\mathrm iX+t_\varepsilon Y$ has
positive definite imaginary part, contradicting
Proposition~\ref{prop:stability}. Thus $bc\ge ad$, which is precisely
\eqref{eq:rayleigh}.
\end{proof}

\subsection{The connection matrix and removal of a vertex}

For $m\in[0,\infty)^{V(H)}$, put $m(C)=\sum_{i\in C}m_i$ and
\begin{equation}\label{eq:diagonal}
 \rho_H(m)=R_H(\diag(m))
    =\sum_{F\in\cF(H)}w^F\prod_{C\in\comp(F)}(1+m(C)).
\end{equation}
Since the empty forest contributes at least one, $\rho_H(m)\ge1$.
We define the real symmetric matrix $M_H(m)$ by
\[
 \tr(M_H(m)X)=\left.D_X\log R_H(A)\right|_{A=\diag(m)}
       \qquad\text{for every real symmetric }X.
\]

The component weights in~\eqref{eq:diagonal} and the two-point function
in~\eqref{eq:gradient} below appear in Caracciolo, Sokal and
Sportiello~\citep[equations~(6.12)--(6.14)]{CSS}, with $\lambda=1$ and
$t_i=1+m_i$ in their notation. The interpretation of $\rho_H$ by
adjoining a vertex is given by Bauerschmidt, Crawford, Helmuth and
Swan~\citep[equation~(2.41)]{BCHS}. We use it to derive a recursion
for $M_H$.

\begin{lemma}\label{lem:kernel}
Adjoin to $H$ a vertex $\star$ joined to each $i$ by an edge of weight
$m_i$, and call the resulting graph $H^\star$. Then
$\rho_H(m)=Z_{H^\star}$, and for all $v,w\in V(H)$,
\[
 (M_H(m))_{vw}
    =\mu_{H^\star}(v\conn w,\ v\not\conn\star).
\]
More explicitly,
\begin{equation}\label{eq:gradient}
 M_H(m)=\frac1{\rho_H(m)}
 \sum_{F\in\cF(H)}w^F\prod_{C\in\comp(F)}(1+m(C))
       \sum_{C\in\comp(F)}\frac{\one_C\one_C^\trans}{1+m(C)}.
\end{equation}
For $v\in V(H)$, set $m^{(v)}_x=m_x+\wt_{vx}$ on $H-v$. Then
\begin{equation}\label{eq:remove}
 \rho_H(m)(M_H(m))_{vv}=\rho_{H-v}(m^{(v)}),
\end{equation}
and, for $w\ne v$,
\begin{equation}\label{eq:vertexrecursion}
 (M_H(m))_{vw}
   =(M_H(m))_{vv}
       \sum_{x\ne v}\wt_{vx}(M_{H-v}(m^{(v)}))_{xw}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a forest $F$ of $H$. To extend it to a forest of $H^\star$, we may
join each of its trees $C$ to $\star$ by at most one edge. The sum of
the weights of these choices is $1+m(C)$, which gives
$Z_{H^\star}=\rho_H(m)$. At $A=\diag(m)$, the matrix in the determinant
defining $R_{\comp(F)}$ is diagonal with entries $1+m(C)$. Hence
\[
 \left.\frac{D_X R_{\comp(F)}(A)}{R_{\comp(F)}(A)}\right|_{A=\diag(m)}
 =\sum_{C\in\comp(F)}\frac{\one_C^\trans X\one_C}{1+m(C)}.
\]
Summing the derivatives with weights $w^F$ and dividing by $\rho_H(m)$
gives~\eqref{eq:gradient}. Conditionally on the restriction to $H$,
the probability that $C$ receives no edge from $\star$ is $1/(1+m(C))$.
This gives the probabilistic interpretation of the entries of $M_H(m)$.

The numerator $\rho_H(m)(M_H(m))_{vw}$ in~\eqref{eq:gradient}
counts forests connecting $v,w$, with the factor $1+m(C)$ omitted
for their common tree. Remove $v$, and write
$\wt_v(C)=\sum_{x\in C}\wt_{vx}$. In the diagonal case $w=v$,
each residual tree $C$ may receive no edge from $v$, contributing
$1+m(C)$, or one edge, contributing $\wt_v(C)$.
The sum of these choices is $1+m^{(v)}(C)$, which proves
\eqref{eq:remove}. If $w\ne v$, the tree containing $w$ must receive
one edge from $v$, so its factor is instead $\wt_v(C)$.
Summing these choices and using~\eqref{eq:gradient} on $H-v$ gives
\[
 \rho_H(m)(M_H(m))_{vw}
   =\rho_{H-v}(m^{(v)})
       \sum_{x\ne v}\wt_{vx}(M_{H-v}(m^{(v)}))_{xw}.
\]
Divide by $\rho_H(m)$ and use~\eqref{eq:remove} to obtain
\eqref{eq:vertexrecursion}.
\end{proof}

\subsection{Monotonicity of the connection probabilities}

We can now answer the question raised at the start of this section.

\begin{proposition}\label{prop:response}
For $u\in V(H)$ and $m\ge0$, the matrix
\[
                         K_u=-\partial_{m_u}M_H(m)
\]
is positive semidefinite and has nonnegative entries. Moreover,
$(K_u)_{vw}>0$ if and only if $u,v,w$ belong to the same positive
component of $H$.
\end{proposition}

\begin{proof}
Write $R=R_H$, $\rho=\rho_H(m)$ and $M=M_H(m)$.
For a real vector $h$ and $X=hh^\trans$, differentiation of the
logarithmic gradient gives
\[
 h^\trans K_uh
   =\left.
     \frac{(D_XR)(D_{E_u}R)-R D_XD_{E_u}R}{R^2}
     \right|_{A=\diag(m)}\ge0
\]
by~\eqref{eq:rayleigh}. This proves positive semidefiniteness.

We next obtain a lower bound for each diagonal entry.
By~\eqref{eq:gradient}, $\rho M_{uv}$ is the sum over forests connecting
$u,v$, with the factor for their common tree omitted. It is therefore
independent of $m_u$, including when $u=v$. Since
$\partial_{m_u}\rho=\rho M_{uu}$, we obtain
$(K_u)_{uv}=M_{uu}M_{uv}$. In particular $(K_u)_{uu}=M_{uu}^2>0$.
Positive semidefiniteness now yields
\[
                 (K_u)_{vv}
                    \ge\frac{(K_u)_{uv}^{\,2}}{(K_u)_{uu}}
                    =M_{uv}^{\,2}.
\]
By~\eqref{eq:gradient}, $M_{uv}>0$ exactly when $u$ and $v$ lie in the
same positive component. Indeed, a path of positive weight gives a
contributing forest, and any contributing forest contains such a path.
In particular, $\partial_{m_u}M_{vv}<0$ within a positive component.

For $v\ne w$ we argue by induction on the number of vertices, the
case of one vertex being settled. In~\eqref{eq:vertexrecursion},
$M_{vv}$ is positive and nonincreasing in every $m_u$. By induction
the sum is nonnegative and nonincreasing in $m_u$ for $u\ne v$, and
it is independent of $m_v$. Thus $(K_u)_{vw}\ge0$. If $u,v,w$ are
in the same positive component, the sum is positive since $M_{vw}>0$,
and $\partial_{m_u}M_{vv}<0$. Hence $(K_u)_{vw}>0$.

Finally, the contributions of the other positive components cancel
between numerator and denominator in~\eqref{eq:gradient}. Thus $M_{vw}$
vanishes between different components, and within a component it
depends only on the $m_i$ in that component. This gives
$(K_u)_{vw}=0$ unless $u,v,w$ lie in the same positive component.
\end{proof}

\section{Inequalities for terminal partitions}\label{sec:terminals}

We allow additional terminals, each in a separate tree avoiding the
distinguished vertices.

Let $\T\subseteq V(G)$ be a set of terminals. For a partition $\pi$ of
$\T$, let $W_\pi$ be the total weight of forests inducing $\pi$. Write
$D$ for the weight of the partition into singletons and $W_{ij}$ for
the weight of the partition whose only nonsingleton block is $\{i,j\}$.
The empty forest contributes one to $D$. Write $x_{ij}=W_{ij}/D$.

Similarly, $T_{abc}$ denotes the weight of the partition with a single
triple $\{a,b,c\}$ and $W_{ab|cd}$ that of the partition with two
pairs $\{a,b\}$ and $\{c,d\}$. In each case all remaining blocks are
singletons. Define
\[
 N_{abc}=DT_{abc}-e_2(W_{ab},W_{ac},W_{bc}),\qquad
 P_{ab|cd}=W_{ab}W_{cd}-DW_{ab|cd}.
\]
We write $N$ and $P$ when the terminals are understood.

\begin{theorem}\label{thm:partitions}
For any terminal set $\T$ and distinct $a,b,c\in\T$,
\begin{equation}\label{eq:triple-partition}
 DT_{abc}\ge e_2(W_{ab},W_{ac},W_{bc}).
\end{equation}
The inequality is strict if and only if a positive component of
$G-\T$ is adjacent to each of $a,b,c$.

For four distinct terminals $a,b,c,d\in\T$,
\begin{equation}\label{eq:pair-partition}
 DW_{ab|cd}\le W_{ab}W_{cd}.
\end{equation}
The inequality is strict if and only if a positive component of
$G-\T$ is adjacent to all four terminals.
\end{theorem}

\subsection{Consequences for connection events}

\begin{proof}[Proof of Theorem~\ref{thm:excess}]
Take $\T=\{a,b,c\}$ in Theorem~\ref{thm:partitions}, so $W_{ij}=X_{ij}$
and $T_{abc}=T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:association}]
If $a=b$ or $a=c$, equality holds in~\eqref{eq:association}. If $b=c\ne a$,
the inequality reads $\tau(a,b)\ge\tau(a,b)^2$. Since the empty forest
has positive probability, this is strict exactly when $a,b$ lie in the
same positive component. For distinct $a,b,c$, the two events occur
together precisely when all three vertices belong to the same tree.
Using $Z_G=D+X_{ab}+X_{ac}+X_{bc}+T$ and
Theorem~\ref{thm:excess}, we obtain
\begin{equation}\label{eq:cov}
\begin{aligned}
 Z_G^2\cov_\mu(\ind{a\conn b},\ind{a\conn c})
 &=TZ_G-(X_{ab}+T)(X_{ac}+T)\\
 &=N_G(a,b,c)+X_{bc}(X_{ab}+X_{ac}+T)\ge0.
\end{aligned}
\end{equation}
The bound on $\tau(b,c)$ follows since $\{a\conn b,\ a\conn c\}$ implies $b\conn c$.

Suppose that $a,b,c$ are distinct. The covariance is positive if
$T>0$ and $X_{bc}>0$, by the term $X_{bc}T$ in~\eqref{eq:cov}.
Conversely, positivity forces $T>0$ by the first line of~\eqref{eq:cov}.
If $X_{bc}=0$, there is no path of positive weight from $b$ to $c$
avoiding $a$. In particular no positive component of $G-\{a,b,c\}$
is adjacent to both $b$ and $c$. Theorem~\ref{thm:excess} then gives
$N_G(a,b,c)=0$, so the covariance vanishes.

Now $T>0$ means that $a,b,c$ belong to the same positive component
of $G$, and $X_{bc}>0$ means that $b$ and $c$ belong to the same
positive component of $G-a$. Indeed, a spanning tree of the component
in the first case, or a path from $b$ to $c$ in the second, suffices.
Together these conditions give precisely the stated criterion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
Both conditioning events contain the empty forest and thus have
positive probability. Take $\T=\{a,b,c,d\}$. On $\mathcal A$, the
five possible terminal partitions have weights
$D,W_{ab},W_{ac},W_{bc},T_{abc}$. If $Z_{\mathcal A}$ is their sum,
the calculation in~\eqref{eq:cov} gives
\[
 Z_{\mathcal A}^2\cov_{\mu(\cdot\mid\mathcal A)}
       (\ind{a\conn b},\ind{a\conn c})
 =N_{abc}+W_{bc}(W_{ab}+W_{ac}+T_{abc})\ge0.
\]
The inequality follows from~\eqref{eq:triple-partition}. As in the
preceding proof, strictness is equivalent to $T_{abc}>0$ and $W_{bc}>0$.
The tree joining $a,b,c$ must now avoid $d$, and the path joining
$b$ to $c$ must avoid both $a$ and $d$. Thus the two conditions say
that a positive component of $G-\{a,d\}$ contains $b$ and $c$ and is
adjacent to $a$.

On $\mathcal B$, the only possible partitions have weights
$D,W_{ab},W_{cd},W_{ab|cd}$. With $Z_{\mathcal B}$ denoting their sum,
\[
 Z_{\mathcal B}^2\cov_{\mu(\cdot\mid\mathcal B)}
       (\ind{a\conn b},\ind{c\conn d})
 =DW_{ab|cd}-W_{ab}W_{cd}=-P_{ab|cd}\le0.
\]
Both the sign and the criterion for strictness follow
from~\eqref{eq:pair-partition}.
\end{proof}

\subsection{Gluing along the terminals}

We turn to the proof of Theorem~\ref{thm:partitions}. Our first step
is to remove all edges between terminals. For three terminals,
the additivity of $N/D^2$ in the following lemma appears in
Schubr~\citep[equation~(2)]{SchubrThree}. We shall also use the lemma
to characterize equality.

\begin{lemma}\label{lem:gluing}
Suppose that $G$ is the union of two graphs whose common vertices are
exactly $\T$ and whose edge sets are disjoint. Then $D$ is the product
of the corresponding quantities for the two graphs, whereas
\[
 x_{ij},\qquad \frac{N}{D^2},\qquad \frac{P}{D^2}
\]
are additive whenever the indicated terminals are distinct. In
particular, adding an edge of weight $h$ between terminals $i,j$
increases $x_{ij}$ by $h$ and leaves $D$, the other $x$'s, $N$ and $P$
unchanged.
\end{lemma}

\begin{proof}
Use primes and double primes for the two graphs. To separate all the
terminals, both pieces must do so. To obtain just the pair $ij$, one
piece must connect that pair and the other must separate all the
terminals. In both cases the union is acyclic, since a cycle using
both pieces would connect two terminals in each of them. Hence
\[
 D=D'D'',\qquad W_{ij}=W'_{ij}D''+D'W''_{ij}.
\]
For the triple block, either one piece supplies the whole triple and
the other the discrete partition, or the two pieces supply two distinct
pairs from $\{ab,ac,bc\}$. Repeating the same pair would create a cycle. Thus
\[
 \frac{T_{abc}}D
 =\frac{T'_{abc}}{D'}+\frac{T''_{abc}}{D''}
   +\sum_{p\ne q}x'_p x''_q,
\]
where the sum is over ordered distinct elements of $\{ab,ac,bc\}$.
These are exactly the mixed terms in $e_2(x'+x'')$. For $ab|cd$, either
one piece supplies both pairs and the other the discrete partition,
or one supplies $ab$ and the other $cd$. The mixed terms are therefore
$x'_{ab}x''_{cd}+x'_{cd}x''_{ab}$. This proves both additivity statements.
The final assertion follows by taking the second graph to consist of
the terminals and the single added edge.
\end{proof}

\subsection{Removing the terminals}

Suppose that no edge joins two terminals, and put $H=G-\T$. For
$i\in\T$, let $\eta^i=(\wt_{iv})_{v\in V(H)}$ be the vector of total
edge weights from $i$ to $H$, and write $\eta^i(C)=\sum_{v\in C}\eta^i_v$.
Set
\[
 m=\sum_{i\in\T}\eta^i,\qquad M=M_H(m).
\]

\begin{lemma}\label{lem:source}
We have $D=\rho_H(m)$ and
\begin{equation}\label{eq:source}
 x_{ij}=(\eta^i)^\trans M\eta^j\quad(i\ne j),\qquad
 Mm+(M_{vv})_v=\one.
\end{equation}
\end{lemma}

\begin{proof}
Fix a forest of $H$. For all the terminals to remain separated, each
tree $C$ may receive at most one terminal edge, giving the factor
$1+m(C)$. This proves $D=\rho_H(m)$. To obtain the partition counted
by $W_{ij}$, exactly one tree must receive an edge from each of $i,j$
and none from the other terminals. Every other tree receives at most
one terminal edge. The distinguished tree therefore contributes
$\eta^i(C)\eta^j(C)$ instead of $1+m(C)$. Formula~\eqref{eq:gradient}
gives the first identity in~\eqref{eq:source}.

For the second identity, fix $v$ and consider the tree $C$ containing
$v$ in~\eqref{eq:gradient}. Its contributions to $(Mm)_v$ and $M_{vv}$
under the same probability measure on forests are respectively
$m(C)/(1+m(C))$ and $1/(1+m(C))$. Their sum is one.
\end{proof}

\subsection{Varying the weight of an edge incident to a terminal}

Continue to assume that no edge joins two terminals. Let $g$ join a
terminal $a$ to $u\in V(H)$, and let $\partial_g$ denote
differentiation in its weight, with all other weights fixed. In $G/g$
we keep the name $a$ for the identified vertex, discard loops and
retain the labels of parallel edges. Write $D_g=\partial_g D$.

The two factors $\eta^a$ and $M$ in the expression for $x_{ai}$ both
vary with $w_g$. The next lemma combines their derivatives into a
single row sum.

\begin{lemma}\label{lem:differential}
For every partition $\pi$ of $\T$, we have
$\partial_gW_\pi=W_\pi(G/g)$. In particular $D_g=D(G/g)\ge1$.

Put $K=K_u=-\partial_{m_u}M_H(m)$ and define a matrix $\mathsf Q$,
indexed by $\T\setminus\{a\}$, by
\[
 \mathsf Q_{ij}=(\eta^i)^\trans K\eta^j
      +\ind{i=j}\sum_v\eta^i_vK_{vv}.
\]
This matrix is positive semidefinite and has nonnegative entries. Moreover,
\begin{equation}\label{eq:source-derivatives}
 \partial_gx_{ij}=-\mathsf Q_{ij}\quad(i,j\ne a,\ i\ne j),\qquad
 \partial_gx_{ai}=\sum_{j\in\T\setminus\{a\}}\mathsf Q_{ij}\quad(i\ne a).
\end{equation}
For distinct $a,b,c\in\T$, put $x=(x_{ab},x_{ac},x_{bc})$. Then
\begin{equation}\label{eq:differentialN}
 \partial_g\left(\frac ND\right)
 =\frac{N(G/g)}{D_g}
       +\frac{D^2}{D_g}e_2(\partial_gx).
\end{equation}
For distinct $a,b,c,d\in\T$, we have
\begin{equation}\label{eq:differentialP}
 \partial_g\left(\frac PD\right)
 =\frac{P(G/g)}{D_g}
       -\frac{D^2}{D_g}
          (\partial_gx_{ab})(\partial_gx_{cd}).
\end{equation}
\end{lemma}

\begin{proof}
Contracting $g$ gives a bijection from forests containing $g$ to
forests of $G/g$, preserving the partition of $\T$. Differentiation
selects precisely these forests and removes the factor $w_g$ from
each monomial. This proves the first assertion even at $w_g=0$.

The matrix $\mathsf Q$ is a Gram matrix for the positive semidefinite
form $K$, plus a nonnegative diagonal matrix. Its entries are nonnegative
by Proposition~\ref{prop:response}.
Only $\eta^a_u$, and hence $m_u$, varies with the weight of $g$.
Differentiating the first identity in~\eqref{eq:source} gives
$\partial_gx_{ij}=-\mathsf Q_{ij}$ for distinct $i,j\ne a$.
For $i\ne a$, differentiating $x_{ai}$ gives the extra term
$(\eta^i)^\trans M\ee_u$. To evaluate it we differentiate the second
identity in~\eqref{eq:source}, which gives $M\ee_u=Km+(K_{vv})_v$.
Hence
\[
 \partial_gx_{ai}
   =(\eta^i)^\trans K(m-\eta^a)+\sum_v\eta^i_v K_{vv}
   =\sum_{j\in\T\setminus\{a\}}\mathsf Q_{ij},
\]
as claimed.

It remains to see why only products of two derivatives occur alongside
the terms on the contracted graph. For any two pairs $p,q$, write
$W_p=Dx_p$ and $W_q=Dx_q$. Expanding the product of their derivatives
gives
\[
 \partial_g\left(\frac{W_pW_q}{D}\right)
 =\frac{(\partial_gW_p)(\partial_gW_q)}{D_g}
  -\frac{D^2}{D_g}(\partial_gx_p)(\partial_gx_q).
\]
Sum this identity over the three terms of $e_2$, and use
$\partial_gT_{abc}=T_{abc}(G/g)$, to obtain
\eqref{eq:differentialN}. Applying it to $p=ab,q=cd$ and using
$\partial_gW_{ab|cd}=W_{ab|cd}(G/g)$ gives
\eqref{eq:differentialP}.
\end{proof}

\subsection{Induction on the number of nonterminal vertices}

\begin{proof}[Proof of Theorem~\ref{thm:partitions}]
We first prove that $N,P\ge0$ by induction on the number of vertices
of $H=G-\T$. By Lemma~\ref{lem:gluing}, we may remove all edges
between terminals. If $H$ is empty, both excesses then vanish.

Suppose that $H$ is nonempty and fix the weights of all edges except
those incident to $a$. When all the latter weights are zero, $a$ is
isolated in every forest of positive weight and $N=P=0$. It suffices
to prove that $N/D$ and $P/D$ are nondecreasing in each of these
weights. For any edge $g$ from $a$ to $H$, the graph $G/g$ has one
fewer vertex outside $\T$. The induction hypothesis applies even if
the contraction creates edges between terminals. Hence the first
terms in~\eqref{eq:differentialN} and~\eqref{eq:differentialP} are
nonnegative.

For the triple, write $\mathcal S=\T\setminus\{a,b,c\}$. To see how
the nonpositive derivative $\partial_g x_{bc}=-\mathsf Q_{bc}$ enters
the calculation, use $e_2(s,t,-q)=(s-q)(t-q)-q^2$ and the row sums
in~\eqref{eq:source-derivatives}. We obtain
\begin{equation}\label{eq:derivative-excess}
 e_2(\partial_gx)
 =\det\begin{pmatrix}
 \mathsf Q_{bb}+\displaystyle\sum_{j\in\mathcal S}\mathsf Q_{bj}
     &\mathsf Q_{bc}\\
 \mathsf Q_{bc}
     &\mathsf Q_{cc}+\displaystyle\sum_{j\in\mathcal S}\mathsf Q_{cj}
 \end{pmatrix}\ge0.
\end{equation}
Indeed, for three terminals the displayed matrix is precisely
$\mathsf Q$. In general it is the $b,c$ principal submatrix of
$\mathsf Q$ plus a diagonal matrix with nonnegative entries.
It is therefore positive semidefinite, so~\eqref{eq:differentialN}
gives $\partial_g(N/D)\ge0$.

For the two pairs,~\eqref{eq:source-derivatives} gives
$\partial_gx_{ab}\ge0$ and $\partial_gx_{cd}=-\mathsf Q_{cd}\le0$.
Hence $\partial_g(P/D)\ge0$ by~\eqref{eq:differentialP}. Increasing
the weights of the edges incident to $a$ one at a time proves both
inequalities.

We now turn to strictness. Suppose that a positive component of $H$
is adjacent to $a,b,c$, and choose an edge $g=au$ of positive weight
with $u$ in that component. For each of $i=b,c$, there is a vertex $v$
in the component with $\eta^i_v>0$. By Proposition~\ref{prop:response},
$(K_u)_{vv}>0$. Thus both diagonal corrections in the $b,c$ principal
submatrix of $\mathsf Q$ are strictly positive. This submatrix is
positive definite, as is the matrix in~\eqref{eq:derivative-excess}.
Hence~\eqref{eq:differentialN} gives $\partial_g(N/D)>0$.
Nonnegativity at a slightly smaller weight of $g$ then implies $N>0$.

If one positive component is adjacent to all four terminals, choose
$g$ in the same way. Now $\mathsf Q_{bb}>0$ and $\mathsf Q_{cd}>0$,
by the strict diagonal and entrywise assertions of
Proposition~\ref{prop:response}. The row-sum formula gives
$\partial_gx_{ab}>0$, while $\partial_gx_{cd}<0$.
Thus~\eqref{eq:differentialP} gives $\partial_g(P/D)>0$ and therefore $P>0$.

For the converse implications, discard zero-weight edges and decompose
$G$ into pieces consisting of $\T$, one positive component of $H$,
and its incident edges. If no component is adjacent to all of $a,b,c$,
each piece has one of these three terminals isolated and its triple
excess is zero. If no component is adjacent to all four terminals,
each piece has one of them isolated and its two-pair excess is zero.
The equality follows by Lemma~\ref{lem:gluing}.
\end{proof}

\section{Edge correlations}\label{sec:edges}

For incident edges, Schubr~\citep{Schubr} proved the stronger result
that the marginal on all edges incident to a vertex has a real stable
generating polynomial. We recover $p_{ef}\le p_ep_f$ directly
from~\eqref{eq:rayleigh}. The difficulty lies in the case of disjoint
edges.

\subsection{From four endpoints to a uniform bound}

Suppose that $e=01$ and $f=23$ have four distinct endpoints. Form
$H=G\setminus\{e,f\}$ by deleting just these two labels. Throughout
this section we normalize by the weight $D$ of the forests of $H$
in which $0,1,2,3$ lie in four different trees. Write
\begin{equation}\label{eq:sectors}
             Z_G/D=n+Aa+Bb+uab,\qquad a=w_e,\quad b=w_f.
\end{equation}
Here $n=Z_H/D$, and $A,B,u$ are the normalized weights of the forests
of $H$ to which we may add $e$, $f$ or both simultaneously, respectively.
The corresponding probabilities under $\mu_H$ are $A/n$, $B/n$ and
$u/n$, as in the formulation of the Rayleigh inequality by
\c{C}i\c{c}eksiz and Ravichandran~\citep[Corollary~3.3]{CR}.
Each class contains the forests separating all four endpoints, so $n,A,B,u\ge1$.

\begin{proposition}\label{prop:local}
For every choice of nonnegative weights on $H$,
\begin{equation}\label{eq:local}
                 1-\frac{AB}{nu}
                 \le\frac{u-1}{4u(u^2+u+1)}.
\end{equation}
\end{proposition}

For $a,b>0$, the conjectured inequality $p_{ef}\le p_ep_f$ is equivalent
to $AB\ge nu$ by~\eqref{eq:transfer} below. The upper bound
in~\eqref{eq:local} vanishes at $u=1$ and tends to zero as
$u\to\infty$. Optimizing over $u$ gives the constant in
Theorem~\ref{thm:edges}.

\pagebreak[3]
\begin{proof}[Proof of Theorem~\ref{thm:edges} assuming Proposition~\ref{prop:local}]
An edge of weight zero is absent almost surely, and two parallel edges
cannot occur together. Suppose next that the edges have just one common
vertex. Remove this vertex and call the remaining graph $H'$. If $m_i$
is the total weight of edges from the removed vertex to $i$, then
$Z_G=\rho_{H'}(m)$ by Lemma~\ref{lem:kernel}. Differentiation in $w_e$
and $w_f$ acts on two different diagonal entries. Corollary~\ref{cor:rayleigh}
therefore gives
\[
       \partial_e Z_G\,\partial_f Z_G
       \ge Z_G\,\partial_e\partial_f Z_G,
\]
where $\partial_g$ denotes differentiation in $w_g$. Multiplication by
$w_e w_f/Z_G^2$ yields $p_{ef}\le p_ep_f$.

Suppose now that $e,f$ are disjoint and $a,b>0$. Differentiating
\eqref{eq:sectors} gives
\begin{equation}\label{eq:transfer}
\begin{aligned}
 \frac{p_{ef}}{p_ep_f}
   &=\frac{u(n+Aa+Bb+uab)}{(A+ub)(B+ua)}\\
   &=1+\frac{nu-AB}{(A+ub)(B+ua)}
     \le\max\left\{1,\frac{nu}{AB}\right\},
\end{aligned}
\end{equation}
since $(A+ub)(B+ua)\ge AB$. In particular the sign of the correlation
is independent of the two positive weights $a,b$.

To deduce $nu/AB\le1+\varepsilon$ from Proposition~\ref{prop:local},
it suffices to bound the right-hand side of~\eqref{eq:local} by
$\varepsilon/(1+\varepsilon)$. After clearing denominators we obtain
a cubic in $u$. At the optimal value of $\varepsilon$ for this
comparison the cubic has a double root.

Indeed, $53\varepsilon+13\varepsilon^2+7\varepsilon^3$ is strictly
increasing on $[0,\infty)$, so the equation in Theorem~\ref{thm:edges}
has a unique positive solution $\varepsilon_*$, which lies in $(0,1/53)$.
Set $\varepsilon=\varepsilon_*$ and
$r=(5+3\varepsilon)/(3-5\varepsilon)\in(1,2)$. Expanding and using
the defining equation gives, for $u\ge1$,
\begin{equation}\label{eq:constant-factorization}
 4\varepsilon u(u^2+u+1)-(1+\varepsilon)(u-1)
 =4\varepsilon(u-r)^2(u+2r+1)\ge0.
\end{equation}
This proves the required bound, with equality in the scalar comparison
at $u=r$. Theorem~\ref{thm:edges} follows from~\eqref{eq:transfer}.
Finally, substitution of the two rational endpoints gives
\[
                  1.0187805362<C_*<1.0187805363.\qedhere
\]
\end{proof}

\subsection{Contracting the second edge}

To prove Proposition~\ref{prop:local}, we first relate $B$ and $u$.
Call $02,03,12,13$ the \emph{cross pairs}. In the notation of
Section~\ref{sec:terminals} for $H$ and $\T=\{0,1,2,3\}$, set
\[
 r_0=x_{02}+x_{03},\qquad r_1=x_{12}+x_{13},\qquad z=x_{01}.
\]
Thus $r_i$ is the normalized weight of the forests whose only
nonsingleton block of terminals is a cross pair containing $i$.

\begin{lemma}\label{lem:threeafter}
We have
\begin{equation}\label{eq:after}
      u=1+r_0+r_1,\qquad
      B=u(1+z)+r_0r_1+\cE,\qquad \cE\ge0,
\end{equation}
where $\cE$ is the three-point excess on $H/(2\sim3)$ divided by $D^2$.
\end{lemma}

\pagebreak[3]
\begin{proof}
Both edges can be added simultaneously precisely for the discrete
partition and for the four partitions with one cross pair and two
singletons. A pair $01$ or $23$ prevents the addition of the corresponding
edge, while a partition with at most two blocks cannot accommodate two
successive mergers. This proves the identity for $u$.

Identify $2$ and $3$ in $H$, denote their image by $\partial$ and
discard loops. Forests of the quotient correspond bijectively to
forests of $H$ separating $2$ and $3$. Indeed, identifying vertices
in different trees joins these trees, whereas identifying the ends
of a path creates a cycle. The total forest weight of the quotient
is therefore $BD$.

The terminals $0,1,\partial$ are separated precisely when all four
original terminals were separated. The partition $0\partial|1$ arises
from $02|1|3$ or $03|1|2$, and similarly for $1\partial|0$. The
partition $01|\partial$ can only come from $01|2|3$. Hence the five
weights in the quotient, divided by $D$, are
\[
 \begin{array}{c|ccccc}
 \text{Partition} & 0|1|\partial & 0\partial|1 & 1\partial|0
                  & 01|\partial & 01\partial \\ \hline
 \text{Weight} & 1 & r_0 & r_1 & z & e_2(r_0,r_1,z)+\cE
 \end{array}
\]
By Theorem~\ref{thm:excess}, $\cE\ge0$. Summing the five weights and
using $u=1+r_0+r_1$ gives~\eqref{eq:after}.
\end{proof}

\subsection{Applying the Rayleigh inequality}

We use the two directions corresponding to the deleted edges. Set
$h=\ee_0-\ee_1$ and $k=\ee_2-\ee_3$, and write $D_h=D_{hh^\trans}$
and $D_k=D_{kk^\trans}$. We first compute the four terms in
\eqref{eq:rayleigh} with two free diagonal entries at $0$ and $1$.

\begin{lemma}\label{lem:restriction}
For $x,y\in\R$ and $X=xE_0+yE_1$, we have
\begin{equation}\label{eq:restriction}
\begin{aligned}
 \frac{R_H(X)}D&=n(1+x+y)+Axy,\\
 \frac{D_hR_H(X)}D&=A(2+x+y),\\
 \frac{D_kR_H(X)}D
   &=2B+(B+1+z+r_1)x+(B+1+z+r_0)y+(u+1)xy,\\
 \frac{D_hD_kR_H(X)}D&=3u+1+(u+1)(x+y).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
A forest separating $0,1$ contributes $(1+x)(1+y)$ to the determinant,
and a forest connecting them contributes $1+x+y$. Their normalized
masses are $A$ and $n-A$, which proves the first identity.

Write $D_i=D_{E_i}$ and $\shift_{ij}=D_{L_{ij}}-D_iD_j$.
By~\eqref{eq:merge}, $\shift_{ij}$ keeps only forests separating $i,j$
and merges their components in the determinant. The operator $D_iD_j$
also keeps only forests separating $i,j$, but removes both components
from the determinant. Indeed, it takes the principal minor obtained by
deleting the two corresponding rows and columns.
We have $D_h=\shift_{01}+D_0D_1$ and $D_k=\shift_{23}+D_2D_3$.
The normalized contribution of $\shift_{01}$ is $A(1+x+y)$.
The contribution of $D_0D_1$ is $A$, since both components are deleted.
This gives the second identity.

For $D_k$, the quotient by $2\sim3$ has total normalized weight $B$,
of which $u$ separates $0,1$. Thus $\shift_{23}$ contributes
$B(1+x+y)+uxy$. The contribution of $D_2D_3$ has constant term $B$.
The variable $x$ survives precisely when $0,2,3$ belong to three
distinct trees. Vertex $1$ may then be in a fourth tree or in any
one of these three trees, giving the coefficient $1+z+r_1$.
Similarly the coefficient of $y$ is $1+z+r_0$. For $xy$ to occur,
all four terminals must be separated, so its coefficient is one.
Adding the two contributions proves the third identity.

Finally, expanding $D_hD_k$ gives the following four contributions,
again divided by $D$.
\[
 \begin{array}{c|cccc}
 \text{Operator} & \shift_{01}\shift_{23} & \shift_{01}D_2D_3
    & D_0D_1\shift_{23} & D_0D_1D_2D_3\\ \hline
 \text{Contribution} & u(1+x+y) & u+x+y & u & 1
 \end{array}
\]
For the first three operators, both mergers must be possible.
In the first case the component containing $0,1$ contributes $1+x+y$.
In the second case this factor survives the deletion of the components
of $2,3$ only if all four terminals were initially separated. In the
third case both diagonal variables disappear. The last operator
requires all four terminals to be separated. Summing the four
contributions proves the last identity.
\end{proof}

\subsection{Choice of the diagonal entries}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Let us first take $x=y=0$ in~\eqref{eq:restriction}. The Rayleigh
inequality~\eqref{eq:rayleigh} gives $4AB\ge n(3u+1)$, hence
$nu/(AB)\le 4u/(3u+1)<4/3$. This recovers the factor $4/3$ of
Leake and Li~\citep[Section~5.3]{LL}.

By~\eqref{eq:after} we have
\[
 t=(1+r_0)(1+r_1)=B-uz-\cE.
\]
To make this product appear in both $xy$ and $(1+r_1)x+(1+r_0)y$,
take $x=-c(1+r_0)$ and $y=-c(1+r_1)$ for $c\in\R$.
Then $x+y=-c(u+1)$, $xy=c^2t$ and $(1+r_1)x=(1+r_0)y=-ct$.
By~\eqref{eq:restriction}, the terms involving $t$ or $z$ in the
Rayleigh difference divided by $D^2$ are
\[
 Ac\bigl((c(u+3)-4)t-(u+1)(2-c(u+1))z\bigr).
\]
Substituting $t=B-uz-\cE$ gives $-Ac(c-2)(u-1)$ as the coefficient
of $z$. Thus $c=2$ eliminates $z$ for every $u\ge1$.

With this choice and $X=xE_0+yE_1$,~\eqref{eq:restriction} becomes
\[
\begin{aligned}
 R_H(X)/D&=-(2u+1)n+4At, &\qquad
 D_hR_H(X)/D&=-2uA,\\
 D_kR_H(X)/D&=-2uB-2(u+1)z+4ut, &\qquad
 D_hD_kR_H(X)/D&=-(2u^2+u+1).
\end{aligned}
\]
In the Rayleigh difference, $t$ and $z$ now occur only through
$t+uz=B-\cE$. By Corollary~\ref{cor:rayleigh},
\begin{equation}\label{eq:certificate}
\begin{aligned}
 0&\le\frac{D_hR_H(X)D_kR_H(X)-R_H(X)D_hD_kR_H(X)}{D^2}\\
  &=4A\bigl(u^2B+(u+1)(t+uz)\bigr)-n(2u+1)(2u^2+u+1)\\
  &=n(u-1)-4(u^2+u+1)(nu-AB)-4(u+1)A\cE.
\end{aligned}
\end{equation}
Dropping the nonpositive last term and dividing by $4nu(u^2+u+1)$
proves \eqref{eq:local}.
\end{proof}

The loss in~\eqref{eq:certificate} comes from $u-1=r_0+r_1$, the
normalized weight of forests inducing a cross pair and two singletons.
For $u>1$ and small $\cE$ the bound still allows $nu>AB$.
The conjectured constant $1$ in~\eqref{eq:transfer} requires $nu\le AB$.

\clearpage
\setlength{\bibsep}{4pt plus 1pt minus 1pt}

\bibliographystyle{plain}

\end{document}